\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.92in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Accretive Matrix Powers and Jordan-Split Noncommutative Sum-of-Squares Inequalities},
  pdfauthor={Yizhe Sun},
  pdfsubject={Accretive matrices, Frobenius norm inequalities, noncommutative sum-of-squares, Jordan decomposition, semidefinite programming, Lean 4 formal verification},
]{hyperref}
\allowdisplaybreaks
\newcommand{\code}[1]{{\small\texttt{#1}}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\RePart}{\mathrm{Re}\,}
\newcommand{\ImPart}{\mathrm{Im}\,}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\diag}{\mathrm{diag}}
\newcommand{\Mat}[1]{M_{#1}(\C)}
\newcommand{\Herm}[1]{\mathcal{H}_{#1}}
\newcommand{\PSD}[1]{\mathcal{H}_{#1}^{+}}

\title[Accretive Matrix Powers \& Jordan-Split NC-SOS]{Accretive Matrix Powers and Jordan-Split Noncommutative Sum-of-Squares Inequalities}

\author{Yizhe Sun}
\email{syzroy@gmail.com}
\date{December 16, 2026}
\thanks{Code, Lean~4 formalization, and scripts: \href{https://github.com/syz51/accretive-matrix-powers-jordan-ncsos}{\texttt{github.com/syz51/accretive-matrix-powers-jordan-ncsos}}. Zenodo Concept DOI: \href{https://doi.org/10.5281/zenodo.24947344}{\texttt{10.5281/zenodo.24947344}}.}

\makeatletter
\g@addto@macro\@setauthors{%
  \vspace{-0.55em}%
  \begin{center}\normalfont\footnotesize\href{mailto:syzroy@gmail.com}{\texttt{syzroy@gmail.com}}\end{center}%
  \vspace{-0.55em}%
}
\makeatother


\begin{document}

\begin{abstract}
For an accretive matrix $T = A + iB$ ($A \succeq 0$, $B = B^*$), the Fan--Hoffman inequality and direct trace expansion yield $\lVert (A + iB)^r \rVert_F^2 \ge \RePart\tr(A^{2r})$ at $r = 1, 2$, whereas for $r \ge 3$ this lower bound fails even for $2 \times 2$ matrices. We investigate the angle-free, dimension-free Frobenius stability constants $c_r^* := \inf_{n \ge 1} \inf_{A \in \PSD{n} \setminus \{0\},\, B \in \Herm{n}} \lVert (A + iB)^r \rVert_F^2 / \RePart\tr(A^{2r})$. At $r = 2$, we extend Frobenius stability beyond the accretive cone to all semibounded real parts $A \succeq -cI$ via a sharp shifted quartic lower bound attained with zero slack. At $r = 3$, a four-square unsplit noncommutative sum-of-squares (NC-SOS) identity gives $c_3^* \ge \frac{23}{48}$, and a full $13 \times 13$ complex dual pseudo-moment certificate proves that $\frac{23}{48}$ is the exact unsplit degree-$6$ NC-SOS ceiling. Spectral Jordan splitting $B = P - M$ ($P, M \succeq 0$, $PM = MP = 0$) breaks this barrier to establish the sharp sextic constant $c_3^* = \frac{73 - 13\sqrt{13}}{54}$ and a tight all-dimension octic bound $\frac{831}{10000}$. We further certify a near-sharp unsplit decic bound $\frac{69}{10000}$ and an unconditional $n = 3$ versus $n = 2$ octic dimension drop via a $2 \times 2$ polynomial SOS and an explicit $3 \times 3$ witness. Every numbered result is formally verified in Lean~4 directly from standard Mathlib definitions.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

A complex matrix $T \in \Mat{n}$ is called \emph{accretive} if its Hermitian (real) part $A := \frac{1}{2}(T + T^*)$ is positive semidefinite ($A \succeq 0$), so that $T = A + iB$ with $A \in \PSD{n}$ and $B := \frac{1}{2i}(T - T^*) \in \Herm{n}$~\cite{HornJohnson1991,Kato1995}.
Accretive and dissipative operators govern stability of non-Hermitian perturbations, evolution semigroups, and numerical-range estimates in matrix analysis~\cite{Bhatia1997,Kato1995}.
A classical baseline comparing an accretive matrix $T = A + iB$ with its real part is the Fan--Hoffman singular-value inequality $\lambda_j(A) \le s_j(A + iB)$ for all $1 \le j \le n$~\cite{FanHoffman1955,Bhatia1997} (which reads $s_j(A) \le s_j(A + iB)$ because $A \succeq 0$); in the Frobenius norm, $\lVert A + iB \rVert_F^2 = \lVert A \rVert_F^2 + \lVert B \rVert_F^2 \ge \lVert A \rVert_F^2$ holds identically for all Hermitian $A, B \in \Herm{n}$.
In the opposite direction, reverse singular-value and norm inequalities for \emph{sector matrices}---those whose numerical range lies in the sector $S_\alpha = \{z \in \C : \RePart z > 0,\, \lvert \ImPart z \rvert \le (\RePart z)\tan\alpha\}$ with semi-angle $\alpha \in [0, \frac{\pi}{2})$---include the upper bound $s_j(T) \le \sec^2(\alpha)\,\lambda_j(A)$ of Drury and Lin~\cite{DruryLin2014}, together with principal-power and unitarily invariant norm extensions by Drury~\cite{Drury2015} and Lin~\cite{Lin2016}, all involving secant factors that diverge as $\alpha \to \frac{\pi}{2}$.

What happens to \emph{lower bounds} on the Frobenius norm of higher powers $T^r = (A + iB)^r$ when $B \in \Herm{n}$ is completely unconstrained and $A \in \PSD{n}$ may be singular (so no finite sector angle $\alpha < \frac{\pi}{2}$ exists)?
At $r = 2$, direct trace expansion shows that the Fan--Hoffman baseline still survives for every accretive matrix:
\begin{equation}\label{eq:r2-baseline}
  \lVert (A + iB)^2 \rVert_F^2
  = \tr(A^4) + \tr(B^4) + 2\,\tr(ABAB)
  = \lVert A^2 \rVert_F^2 + \lVert B^2 \rVert_F^2 + 2\,\lVert A^{1/2} B A^{1/2} \rVert_F^2
  \ge \lVert A^2 \rVert_F^2,
\end{equation}
because $A \succeq 0$ forces $\tr(ABAB) = \lVert A^{1/2} B A^{1/2} \rVert_F^2 \ge 0$.
At $r \ge 3$, however, this baseline collapses sharply: noncommuting imaginary perturbations $iB$ can cancel a substantial fraction of $\lVert A^r \rVert_F^2$ even for $2 \times 2$ rank-$1$ accretive matrices (for instance, at $r = 3$, taking $A = \diag(1, 0)$ and $B = \sqrt{(\sqrt{13}-1)/6}\,\sigma_x$ drops $\lVert (A + iB)^3 \rVert_F^2 / \lVert A^3 \rVert_F^2$ from $1$ to $\frac{73 - 13\sqrt{13}}{54} \approx 0.48385$).
Motivated both by this stability collapse for accretive powers and by recent comparisons between symmetric powers of noncommuting matrix sums and decoupled trace counterparts~\cite{KumarMeka2026}, we study the angle-free, dimension-dependent and dimension-free Frobenius stability constants
\begin{equation}\label{eq:cr-def}
  c_r^*(n) \;:=\; \inf_{\substack{A \in \PSD{n} \setminus \{0\} \\ B \in \Herm{n}}} \frac{\lVert (A + iB)^r \rVert_F^2}{\RePart\tr(A^{2r})},
  \qquad
  c_r^* \;:=\; \inf_{n \ge 1} c_r^*(n)
  \qquad (r \ge 3),
\end{equation}
using tracial noncommutative sum-of-squares (NC-SOS) optimization~\cite{KlepPovh2016,BurgdorfKlepPovh2016} together with spectral Jordan splitting $B = P - M$ ($P, M \in \PSD{n}$, $PM = MP = 0$).

\subsection*{Notation}
Throughout, $\Mat{n}$ is the algebra of $n \times n$ complex matrices with identity $I = I_n$, conjugate transpose $M^*$, trace $\tr(M)$, and squared Frobenius norm $\lVert M \rVert_F^2 := \RePart\tr(M^* M)$.
We write $\Herm{n}$ for Hermitian matrices, $\PSD{n}$ for positive semidefinite (PSD) matrices ($A \succeq 0$), $X \preceq Y$ for the Loewner order ($Y - X \succeq 0$), and $A^{1/2} \in \PSD{n}$ for the unique PSD square root of $A \in \PSD{n}$.
For $H \in \Herm{n}$ and $M \in \Mat{n}$, $\lambda_1(H) \ge \dots \ge \lambda_n(H)$ and $s_1(M) \ge \dots \ge s_n(M)$ denote their eigenvalues and singular values in nonincreasing order (counted with multiplicity); note that $\RePart\tr(A^{2r}) = \tr(A^{2r}) = \lVert A^r \rVert_F^2$ for every $A \in \Herm{n}$ and $r \ge 1$.
Standard matrix units are $E_{ij} \in \Mat{n}$, $\mathbf{1} = (1, \dots, 1)^\top \in \C^n$ is the all-ones vector, and $\sigma_x = \bigl(\begin{smallmatrix} 0 & 1 \\ 1 & 0 \end{smallmatrix}\bigr)$, $\sigma_y = \bigl(\begin{smallmatrix} 0 & -i \\ i & 0 \end{smallmatrix}\bigr)$ are the Pauli matrices.

\subsection*{Summary of Main Results}
When $A \succeq 0$ is relaxed to semiboundedness $A + cI \succeq 0$ ($c > 0$), no positive homogeneous ratio bound $\lVert (A + iB)^r \rVert_F^2 \ge \gamma\,\RePart\tr(A^{2r})$ survives for any $r \ge 2$ (as shown already by the $2 \times 2$ nilpotent matrix $E_{12} = \frac{1}{2}\sigma_x + \frac{i}{2}\sigma_y$, for which $A = \frac{1}{2}\sigma_x$ satisfies $A + \frac{1}{2}I \succeq 0$ and $\RePart\tr(A^{2r}) = 2^{1-2r} > 0$, yet $(A + iB)^r = 0$).
At $r = 2$, however, a sharp additive shift still controls $\lVert (A + iB)^2 \rVert_F^2$ from below once the positive eigenvalues of $A$ exceed the scale of $c$.

\begin{theorem}[Shifted Quartic Lower Bound for Semibounded $A$]\label{thm:shifted-quartic}
For every $n \ge 1$, all $A, B \in \Herm{n}$, and every $c \in \R$ with $A + cI \succeq 0$,
\[
  \sum_{j=1}^n \lambda_j(A)^4 - 2c^2 \sum_{j=1}^n \max(\lambda_j(A), 0)^2 \;\le\; \lVert (A + iB)^2 \rVert_F^2.
\]
Equality is attained with zero slack at $n = 2$ by $A = \diag(3, -\frac{1}{2})$, $B = \sqrt{\frac{3}{2}}\,\sigma_x$, and $c = \frac{1}{2}$, where both sides equal $\frac{1225}{16}$.
\end{theorem}

Turning to accretive matrices ($A \in \PSD{n}$, $B \in \Herm{n}$) at degree $r = 3$, our main structural result shows that the standard unsplit degree-$6$ NC-SOS relaxation hits an exact wall strictly below $c_3^*$, and that spectral Jordan splitting $B = P - M$ closes the gap completely.
Throughout Theorem~\ref{thm:sextic}, we assign weights $w(R) = 1$ and $w(B) = 2$ in the free $*$-algebra $\C\langle R, B \rangle$ ($R^* = R$, $B^* = B$, representing $A = R^2$), so that $\lVert (R^2 + iB)^3 \rVert_F^2 - c\,\RePart\tr(R^{12})$ is weighted-homogeneous of degree $12$ and the full degree-$6$ monomial basis consists of all $13$ weight-$6$ words in $\{R, B\}$.

\begin{theorem}[Sharp Sextic Constant and Exact Unsplit $\frac{23}{48}$ NC-SOS Ceiling]\label{thm:sextic}
Let $c_3^* := \frac{73 - 13\sqrt{13}}{54} \approx 0.4838487670$, so that $\frac{23}{48} < c_3^*$.
\begin{enumerate}
  \item[\textup{(i)}] \textup{(One-line unsplit $\frac{23}{48}$ identity.)} For every $n \ge 1$ and all $R, B \in \Herm{n}$ with $A := R^2$,
  \begin{align}\label{eq:23-48}
    48\,\lVert (A + iB)^3 \rVert_F^2
    &\;=\; 23\,\RePart\tr(A^6) + \lVert 5 A^3 - 12 R B^2 R \rVert_F^2
     + 12\,\lVert A^2 B + B A^2 - 2 A B A - 2 B^3 \rVert_F^2 \nonumber\\
    &\quad + 72\,\lVert A B A \rVert_F^2 + 192\,\lVert A R B R \rVert_F^2.
  \end{align}
  Consequently, $\frac{23}{48}\,\RePart\tr(A^6) \le \lVert (A + iB)^3 \rVert_F^2$ for every $A \in \PSD{n}$ and $B \in \Herm{n}$.
  \item[\textup{(ii)}] \textup{(Full $13$-word complex unsplit dual ceiling.)} No finite sum of squares $\sum_{m=1}^k p_m^* p_m$ of arbitrary complex linear combinations $p_m \in \C\langle R, B \rangle$ of the $13$ weight-$6$ words in $(R, B)$ whose formal $\RePart\tr$ expansion matches $\lVert (R^2 + iB)^3 \rVert_F^2 - c\,\RePart\tr(R^{12})$ on every weight-$12$ cyclic-reversal word class can certify $c > \frac{23}{48}$. In particular, $\frac{23}{48}$ is the exact ceiling of the unsplit degree-$6$ tracial NC-SOS relaxation.
  \item[\textup{(iii)}] \textup{(Exact Jordan-split sharp bound.)} For every $n \ge 1$, every $A \in \PSD{n}$, and every $B \in \Herm{n}$,
  \[
    c_3^*\,\RePart\tr(A^6) \;\le\; \lVert (A + iB)^3 \rVert_F^2.
  \]
  Equality is attained at $n = 2$ by $A = \diag(1, 0)$ and $B = \sqrt{(\sqrt{13}-1)/6}\,\sigma_x$ (so $c_3^*(2) = c_3^* = \frac{73 - 13\sqrt{13}}{54}$).
\end{enumerate}
\end{theorem}

Finally, extending the Jordan-split and unsplit hierarchies to $r = 4, 5$ yields a tight all-dimension octic lower bound, a near-sharp decic lower bound, and a genuine dimension-dependence phenomenon: unlike $r = 3$ (where $c_3^* = c_3^*(2)$ is achieved on $2 \times 2$ matrices), at $r = 4$ the optimal constant drops strictly from $n = 2$ to $n = 3$.

\begin{theorem}[Octic and Decic NC-SOS Bounds and $n = 3 < 2$ Dimension Drop]\label{thm:octic-decic}
Let $n \ge 1$.
\begin{enumerate}
  \item[\textup{(i)}] \textup{(All-dimension octic and decic lower bounds.)} For every $A \in \PSD{n}$ and $B \in \Herm{n}$,
  \[
    \frac{831}{10000}\,\RePart\tr(A^8) \;\le\; \lVert (A + iB)^4 \rVert_F^2,
    \qquad
    \frac{69}{10000}\,\RePart\tr(A^{10}) \;\le\; \lVert (A + iB)^5 \rVert_F^2.
  \]
  \item[\textup{(ii)}] \textup{(Unconditional strict $n = 3 < n = 2$ octic separation.)} Every nonzero $A \in \PSD{2}$ and every $B \in \Herm{2}$ satisfy
  \[
    \frac{877}{10000}\,\RePart\tr(A^8) \;<\; \lVert (A + iB)^4 \rVert_F^2,
  \]
  whereas the explicit $3 \times 3$ pair $A = E_{11} \in \PSD{3}$ and $B = \sqrt{\frac{416}{1000}}(E_{12} + E_{21}) + \sqrt{\frac{73}{1000}}(E_{23} + E_{32}) \in \Herm{3}$ (which also obeys $\tr(B) = \tr(AB) = 0$) satisfies
  \[
    \lVert (A + iB)^4 \rVert_F^2 \;<\; \frac{832}{10000}\,\RePart\tr(A^8).
  \]
  In particular, $\frac{831}{10000} \le c_4^* \le c_4^*(3) < \frac{832}{10000} < \frac{877}{10000} \le c_4^*(2)$.
\end{enumerate}
\end{theorem}

The LaTeX source, complete Lean~4 formalization, and $60$-digit FLINT/SymPy verification suite are archived at
\href{https://github.com/syz51/accretive-matrix-powers-jordan-ncsos}{\nolinkurl{github.com/syz51/accretive-matrix-powers-jordan-ncsos}}
with Zenodo Concept DOI \href{https://doi.org/10.5281/zenodo.24947344}{\nolinkurl{10.5281/zenodo.24947344}}.
This paper is the third of three focused, journal-ready manuscripts separated from the author's archival compendium
(\href{https://doi.org/10.5281/zenodo.24864983}{\nolinkurl{10.5281/zenodo.24864983}}; Palomar Registry
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000007\&version=1}{\nolinkurl{PALOMAR-2026-12-06-000007}}),
alongside companion repositories on \href{https://github.com/syz51/matrix-multinomial-schatten-majorization}{matrix multinomial and Schatten parallelogram inequalities}
and \href{https://github.com/syz51/zhang-binomial-majorization-obstruction}{Zhang's binomial majorization problem}.
Relative to Section~5 of that compendium, the present paper supplies the accretive/sectorial literature context, corrects minor statement edge cases at $A = 0$ and in the Jordan-splitting example, and upgrades Theorem~\ref{thm:sextic}(ii) to an exact, fully formalized $13 \times 13$ complex dual proof over all $13$ weight-$6$ words in $(R, B)$.

\section{Shifted Quartic Lower Bound for Semibounded Real Parts}\label{sec:quartic}

\emph{Proof Strategy Roadmap.}
Why does the $r = 2$ accretive baseline~\eqref{eq:r2-baseline} fail as soon as $A$ acquires negative eigenvalues?
In $\lVert (A + iB)^2 \rVert_F^2 = \tr(A^4) + \tr(B^4) + 2\,\tr(ABAB)$, the cross term $2\,\tr(ABAB)$ couples the positive and negative spectral subspaces of $A$ with a negative sign whenever $B$ maps between them.
To absorb this negative coupling without losing sharpness, we split $A = A_+ - A_-$ along complementary orthogonal spectral projections $P, Q = I - P$ onto the positive and nonpositive eigenspaces of $A$, isolating the off-diagonal compression $M := P B Q B P \succeq 0$.
Dropping the off-diagonal block $P B^2 Q$ together with the diagonal-block squares $(PBP)^2$ and $(QBQ)^2$ inside $B^2$ bounds $\tr(B^4) \ge 2\,\tr(M^2)$ while $A_- \preceq c Q$ bounds $\tr(ABAB) \ge -2c\,\tr(A_+ M)$, and completing the matrix Frobenius square $2\lVert M - c A_+ \rVert_F^2 \ge 0$ produces the exact shift $-2c^2 \tr(A_+^2)$ (attained whenever $PBP = 0$, $QBQ = 0$, $A_- = cQ$, and $M = c A_+$).

\begin{proof}[Proof of Theorem~\ref{thm:shifted-quartic}]
Choose a unitary matrix $U \in \Mat{n}$ such that $U^* A U = D := \diag(\lambda_1, \dots, \lambda_n)$, and set $\widetilde{B} := U^* B U \in \Herm{n}$.
Because $A + cI \succeq 0$, unitary congruence gives $D + cI \succeq 0$, so $\lambda_j + c \ge 0$ for every $1 \le j \le n$.
Unitary invariance of the Frobenius norm and trace allows us to work directly with $(D, \widetilde{B})$; for brevity we write $B$ in place of $\widetilde{B}$ below.

Let $P := \diag(\mathbf{1}_{\{\lambda_j > 0\}})$ and $Q := I - P = \diag(\mathbf{1}_{\{\lambda_j \le 0\}})$, so $P^* = P = P^2$, $Q^* = Q = Q^2$, and $PQ = QP = 0$.
Define the PSD square roots $R_+ := \diag(\sqrt{\max(\lambda_j, 0)})$ and $R_- := \diag(\sqrt{\max(-\lambda_j, 0)})$, together with $A_+ := R_+^2 = \diag(\max(\lambda_j, 0))$ and $A_- := R_-^2 = \diag(\max(-\lambda_j, 0))$.
Then $D = A_+ - A_-$ and $P R_+ = R_+ P = R_+$ (hence $P A_+ = A_+ P = A_+$).
Moreover, $cQ - A_- \succeq 0$ for every $c \in \R$: on indices with $\lambda_j > 0$ we have $(cQ - A_-)_{jj} = 0$, while on indices with $\lambda_j \le 0$ we have $(cQ - A_-)_{jj} = c + \lambda_j \ge 0$ (in particular, if $c < 0$, then $\lambda_j \ge -c > 0$ for all $j$, so $Q = A_- = 0$ and $cQ - A_- = 0 \succeq 0$).

Expanding $(D + iB)^2 = (D^2 - B^2) + i(DB + BD)$ and using $\tr(D^2 B^2) = \tr(B^2 D^2)$ yields the exact identity
\begin{equation}\label{eq:quartic-expand}
  \lVert (D + iB)^2 \rVert_F^2
  \;=\; \tr(D^4) + \tr(B^4) + 2\,\tr(DBDB).
\end{equation}
Define the Hermitian PSD compressions $M := P B Q B P = (Q B P)^*(Q B P) \succeq 0$ and $N := Q B P B Q = (P B Q)^*(P B Q) \succeq 0$.
We claim that $\tr(B^4) \ge 2\,\tr(M^2)$.
Writing $B^2 = P B^2 P + Q B^2 Q + P B^2 Q + Q B^2 P$ and using $PQ = QP = 0$ together with cyclicity of trace gives
\[
  \tr(B^4)
  \;=\; \tr\!\bigl((P B^2 P)^2\bigr) + \tr\!\bigl((Q B^2 Q)^2\bigr) + 2\,\lVert P B^2 Q \rVert_F^2
  \;\ge\; \tr\!\bigl((P B^2 P)^2\bigr) + \tr\!\bigl((Q B^2 Q)^2\bigr).
\]
Since $P B^2 P = P B (P + Q) B P = (PBP)^2 + M$ with $(PBP)^2 \succeq 0$ and $M \succeq 0$, expanding $((PBP)^2 + M)^2$ and noting that $\tr((PBP)^4) = \lVert (PBP)^2 \rVert_F^2 \ge 0$ and $\tr((PBP)^2 M) = \lVert PBP(QBP)^* \rVert_F^2 \ge 0$ gives $\tr((P B^2 P)^2) \ge \tr(M^2)$.
Analogously, $Q B^2 Q = (QBQ)^2 + N$ gives $\tr((Q B^2 Q)^2) \ge \tr(N^2)$.
By cyclicity of trace, $\tr(M^2) = \tr(P B Q B P B Q B) = \tr(Q B P B Q B P B) = \tr(N^2)$, establishing $\tr(B^4) \ge 2\,\tr(M^2)$.

Next, expand the cross term in~\eqref{eq:quartic-expand}:
\[
  \tr(DBDB)
  \;=\; \tr(A_+ B A_+ B) + \tr(A_- B A_- B) - 2\,\tr(A_+ B A_- B).
\]
The first two terms equal $\lVert R_+ B R_+ \rVert_F^2 \ge 0$ and $\lVert R_- B R_- \rVert_F^2 \ge 0$.
For the subtracted term, setting $W := R_+ B$ so that $W^* W = B A_+ B \succeq 0$ and using $P A_+ = A_+ P = A_+$ with cyclicity of trace, we have
\[
  c\,\tr(A_+ M) - \tr(A_+ B A_- B)
  \;=\; \tr\!\bigl(B A_+ B\,(cQ - A_-)\bigr)
  \;=\; \tr\!\bigl(W^* W\,(cQ - A_-)\bigr)
  \;\ge\; 0,
\]
because the trace of a product of two PSD matrices is nonnegative.
Hence $\tr(DBDB) \ge -2c\,\tr(A_+ M)$.

Substituting $\tr(B^4) \ge 2\,\tr(M^2)$ and $\tr(DBDB) \ge -2c\,\tr(A_+ M)$ into~\eqref{eq:quartic-expand} and completing the Frobenius square $2\lVert M - c A_+ \rVert_F^2 = 2\,\tr(M^2) - 4c\,\tr(A_+ M) + 2c^2\,\tr(A_+^2) \ge 0$ yields
\begin{align*}
  \lVert (D + iB)^2 \rVert_F^2
  &\;\ge\; \tr(D^4) + 2\,\tr(M^2) - 4c\,\tr(A_+ M) \\
  &\;\ge\; \tr(D^4) - 2c^2\,\tr(A_+^2)
   \;=\; \sum_{j=1}^n \lambda_j^4 - 2c^2 \sum_{j=1}^n \max(\lambda_j, 0)^2.
\end{align*}
Finally, at $A = \diag(3, -\frac{1}{2})$, $B = \sqrt{\frac{3}{2}}\,\sigma_x$, and $c = \frac{1}{2}$, we have $A + \frac{1}{2}I = \diag(\frac{7}{2}, 0) \succeq 0$, $P = E_{11}$, $Q = E_{22}$, $M = \diag(\frac{3}{2}, 0) = c A_+$, and direct $2 \times 2$ multiplication confirms that both sides equal $3^4 + (-\frac{1}{2})^4 - 2(\frac{1}{2})^2 3^2 = \frac{1225}{16}$.
\end{proof}

Theorem~\ref{thm:shifted-quartic} recovers a strictly positive lower bound whenever $A \neq 0$ and every positive eigenvalue of $A$ exceeds $\sqrt{2}\,\lvert c \rvert$ (reducing to~\eqref{eq:r2-baseline} at $c = 0$).
By contrast, when $A + cI \succeq 0$ with $c > 0$, an $r$-nilpotent matrix $U = A + iB$ has $\lVert (A + iB)^r \rVert_F^2 = 0$; scaling $I + U + U^* \succeq 0$ shows how large $\lambda_1(A)$ can be relative to $c$.
For completeness, we record this nilpotent threshold as an auxiliary specialization of standard $r$-block PSD pinching~\cite{Bhatia1997} (formalized in Lean~4 in Table~B of \code{lean/INDEX.md} and excluded from our main-theorem count).

\begin{lemma}[Auxiliary; specialization of $r$-block PSD pinching~{\cite{Bhatia1997}}, formalized for completeness]\label{lem:nilpotent-barrier}
Let $n, r \ge 1$. For every $U \in \Mat{n}$ satisfying $U^r = 0$ and $I + U + U^* \succeq 0$, one has $I + U + U^* \preceq r I$.
Moreover, the strictly upper-triangular all-ones matrix $U_r \in \Mat{r}$ with entries $(U_r)_{ij} = 1$ for $i < j$ and $0$ otherwise satisfies $U_r^r = 0$, $I + U_r + U_r^* = \mathbf{1}\mathbf{1}^* \succeq 0$, and $(I + U_r + U_r^*)\mathbf{1} = r\mathbf{1}$.
\end{lemma}

\begin{proof}
Set $H := I + U + U^* \succeq 0$, and form the nested kernel flag $V_k := \ker(U^k)$ ($0 = V_0 \subseteq V_1 \subseteq \dots \subseteq V_r = \C^n$) with orthogonal increments $W_k := V_k \cap V_{k-1}^\perp$ ($1 \le k \le r$) and orthogonal projections $P_k$ onto $W_k$.
Since $U(V_k) \subseteq V_{k-1}$, we have $P_k U P_k = 0$ and hence $P_k H P_k = P_k$ for each $1 \le k \le r$.
Decomposing any $v \in \C^n$ as $v = \sum_{k=1}^r v_k$ with $v_k := P_k v \in W_k$, positive semidefiniteness of $H$ gives the elementary pinching bound
\begin{align*}
  0 \;\le\; \sum_{j,k=1}^r \langle v_j - v_k, H(v_j - v_k) \rangle
  &\;=\; 2r \sum_{k=1}^r \langle v_k, H v_k \rangle - 2\,\langle v, H v \rangle \\
  &\;=\; 2r \sum_{k=1}^r \lVert v_k \rVert^2 - 2\,\langle v, H v \rangle
   \;=\; 2r\,\lVert v \rVert^2 - 2\,\langle v, H v \rangle,
\end{align*}
so $\langle v, (rI - H) v \rangle \ge 0$, i.e.\ $H \preceq rI$.
For $U_r \in \Mat{r}$, induction on $k \ge 0$ gives $(U_r^k)_{ij} = 0$ whenever $j < i + k$, whence $U_r^r = 0$, while $I + U_r + U_r^* = \mathbf{1}\mathbf{1}^* \succeq 0$ satisfies $(I + U_r + U_r^*)\mathbf{1} = r\mathbf{1}$.
\end{proof}

\section{The Sextic Unsplit Wall and Exact Jordan-Split Solution}\label{sec:sextic}

\emph{Proof Strategy Roadmap.}
At $r = 3$, expanding $(A + iB)^3 = X + iY$ with Hermitian parts $X := A^3 - AB^2 - BAB - B^2 A$ and $Y := A^2 B + ABA + BA^2 - B^3$ yields $\lVert (A + iB)^3 \rVert_F^2 = \tr(X^2) + \tr(Y^2)$.
Collecting cyclic-reversal word orbits in $(A, B)$ gives the $8$-orbit trace expansion
\begin{align}\label{eq:sextic-expansion}
  \lVert (A + iB)^3 \rVert_F^2
  &\;=\; \RePart\tr\bigl(A^6 - 2 A^4 B^2 + 2 A^3 B A B + 3 A^2 B A^2 B \nonumber\\
  &\qquad\qquad\quad + 3 A B^2 A B^2 - 2 A^2 B^4 + 2 A B^3 A B + B^6\bigr).
\end{align}
To encode $A \succeq 0$ inside a free $*$-algebra relaxation, the standard unsplit approach introduces a Hermitian square root $R = A^{1/2}$ (so $A = R^2$) and seeks a tracial sum of squares in the $13$ weight-$6$ words in $\{R, B\}$.
Below we show that this unsplit relaxation stalls at the exact wall $\frac{23}{48}$: four explicit Frobenius squares attain $\frac{23}{48}$, and a $13 \times 13$ PSD dual pseudo-moment functional---whose positivity requires activating the non-$(A, B)$ moment $L(R^3 B^2 R B^2) = \frac{25}{144}$---forbids any larger constant.
Breaking past $\frac{23}{48}$ to the sharp constant $c_3^* = \frac{73 - 13\sqrt{13}}{54}$ requires splitting $B = P - M$ into orthogonal PSD parts, which adjoins nonnegative words such as $\tr(A P^2 A M) = \lVert M^{1/2} A P \rVert_F^2 \ge 0$ absent from the unsplit algebra.

\subsection{The full \texorpdfstring{$13$}{13}-word complex dual certificate at \texorpdfstring{$\frac{23}{48}$}{23/48}}
To certify the exact unsplit degree-$6$ NC-SOS ceiling in Theorem~\ref{thm:sextic}(ii) without any unproved symmetry-reduction assumption, we work directly on the complete basis of all $13$ weight-$6$ words in $\{R, B\}$ ($w(R) = 1$, $w(B) = 2$, $R^2 = A$):
\begin{align*}
  \mathcal{W}_{\mathrm{even}} &\;=\; \bigl(R^6,\; R^2 B^2,\; R B R B,\; R B^2 R,\; B R^2 B,\; B R B R,\; B^2 R^2\bigr)
  && (w_0, \dots, w_6), \\
  \mathcal{W}_{\mathrm{odd}} &\;=\; \bigl(R^4 B,\; R^3 B R,\; R^2 B R^2,\; R B R^3,\; B R^4,\; B^3\bigr)
  && (w_7, \dots, w_{12}).
\end{align*}
Define a cyclic- and reversal-invariant real linear pseudo-moment functional $L$ on weight-$12$ words in $\{R, B\}$ as follows:
\begin{itemize}
  \item On the eight $(A, B)$ cyclic-reversal orbits (where every cyclic run of $R$'s has even length), set
  \[
    L(A^6) = 1,\quad
    L(A^4 B^2) = \frac{5}{12},\quad
    L(A^2 B^4) = L(B^6) = \frac{5}{24},\quad
    L(A B^2 A B^2) = \frac{25}{144},
  \]
  and $L(A^3 B A B) = L(A^2 B A^2 B) = L(A B^3 A B) = 0$.
  \item On the seven even-$B$ non-$(A, B)$ cyclic-reversal orbits, set the \emph{single} free orbit
  \[
    L(R^3 B^2 R B^2) \;=\; \frac{25}{144},
  \]
  and set the remaining six even-$B$ non-$(A, B)$ orbits (as well as every odd-$B$ orbit) to $0$.
\end{itemize}

Because $L$ vanishes on every word containing an odd number of $B$'s, the $13 \times 13$ real-symmetric moment matrix $M_{13}$ with entries $(M_{13})_{ij} := L(w_i^* w_j)$ splits cleanly into a $7 \times 7$ even-$B$ block $G_{\mathrm{even}}$ and a $6 \times 6$ odd-$B$ block $G_{\mathrm{odd}}$:
\[
  G_{\mathrm{even}} =
  \begin{pmatrix}
    1 & \tfrac{5}{12} & 0 & \tfrac{5}{12} & 0 & 0 & \tfrac{5}{12} \\[2pt]
    \tfrac{5}{12} & \tfrac{5}{24} & 0 & \tfrac{25}{144} & 0 & 0 & \tfrac{25}{144} \\[2pt]
    0 & 0 & 0 & 0 & 0 & 0 & 0 \\[2pt]
    \tfrac{5}{12} & \tfrac{25}{144} & 0 & \tfrac{25}{144} & 0 & 0 & \tfrac{25}{144} \\[2pt]
    0 & 0 & 0 & 0 & \tfrac{25}{144} & 0 & 0 \\[2pt]
    0 & 0 & 0 & 0 & 0 & 0 & 0 \\[2pt]
    \tfrac{5}{12} & \tfrac{25}{144} & 0 & \tfrac{25}{144} & 0 & 0 & \tfrac{5}{24}
  \end{pmatrix},
  \qquad
  G_{\mathrm{odd}} =
  \begin{pmatrix}
    \tfrac{5}{12} & 0 & 0 & 0 & 0 & \tfrac{5}{24} \\[2pt]
    0 & 0 & 0 & 0 & 0 & 0 \\[2pt]
    0 & 0 & 0 & 0 & 0 & 0 \\[2pt]
    0 & 0 & 0 & 0 & 0 & 0 \\[2pt]
    0 & 0 & 0 & 0 & \tfrac{5}{12} & \tfrac{5}{24} \\[2pt]
    \tfrac{5}{24} & 0 & 0 & 0 & \tfrac{5}{24} & \tfrac{5}{24}
  \end{pmatrix}.
\]
Indexing the rows and columns of $G_{\mathrm{even}}$ by $w_0, \dots, w_6$, the off-diagonal entries $(G_{\mathrm{even}})_{w_1, w_3} = (G_{\mathrm{even}})_{w_3, w_6} = L(R^3 B^2 R B^2) = \frac{25}{144}$ are essential: if one naively sets $L(R^3 B^2 R B^2) = 0$, the $4 \times 4$ principal submatrix on $(R^6, R^2 B^2, R B^2 R, B^2 R^2)$ becomes indefinite with $u^\top M_4 u = -\frac{7}{8} < 0$ at $u = (1, -1, -2, -1)^\top$ (minimum eigenvalue $\approx -0.1603$).
With $L(R^3 B^2 R B^2) = \frac{25}{144}$, however, the entire $13 \times 13$ Hermitian quadratic form factors identically into six squares over all $v = (v_0, \dots, v_{12}) \in \C^{13}$:
\begin{align}\label{eq:13x13-sos}
  \sum_{i,j=0}^{12} \overline{v_i} v_j\, L(w_i^* w_j)
  &\;=\; \left\lvert v_0 + \frac{5}{12}(v_1 + v_3 + v_6) \right\rvert^2
   + \frac{5}{144}\lvert v_1 \rvert^2
   + \frac{25}{144}\lvert v_4 \rvert^2
   + \frac{5}{144}\lvert v_6 \rvert^2 \nonumber\\
  &\quad + \frac{5}{12}\left\lvert v_7 + \frac{1}{2} v_{12} \right\rvert^2
   + \frac{5}{12}\left\lvert v_{11} + \frac{1}{2} v_{12} \right\rvert^2
  \;\ge\; 0.
\end{align}

\subsection{Proof of Theorem~\ref{thm:sextic}}

\begin{proof}[Proof of Theorem~\ref{thm:sextic}]
We verify the constant inequality $\frac{23}{48} < c_3^*$ first: since $\sqrt{13} < \frac{360556}{100000}$ (as $360556^2 = 130000629136 > 13 \cdot 10^{10}$), we have $c_3^* = \frac{73 - 13\sqrt{13}}{54} > \frac{73 - 13 \cdot 3.60556}{54} > 0.48384 > 0.47917 > \frac{23}{48}$ (a gap of $0.968\%$).

\emph{Part~\textup{(i)}.}
Let $R, B \in \Herm{n}$ and $A := R^2$.
Expanding each squared Frobenius norm on the right-hand side of~\eqref{eq:23-48} via $\lVert M \rVert_F^2 = \RePart\tr(M^* M)$, cyclicity of trace, and $\RePart\tr(M^*) = \RePart\tr(M)$ gives:
\begin{align*}
  \lVert 5 A^3 - 12 R B^2 R \rVert_F^2 &\;=\; \RePart\tr(25 A^6 - 120 A^4 B^2 + 144 A B^2 A B^2), \\
  \lVert A^2 B + B A^2 - 2 A B A - 2 B^3 \rVert_F^2 &\;=\; \RePart\tr\bigl(2 A^4 B^2 + 6 A^2 B A^2 B - 8 A^3 B A B \\
  &\qquad\qquad\quad - 8 A^2 B^4 + 8 A B^3 A B + 4 B^6\bigr), \\
  \lVert A B A \rVert_F^2 &\;=\; \RePart\tr(A^2 B A^2 B), \qquad
  \lVert A R B R \rVert_F^2 \;=\; \RePart\tr(A^3 B A B).
\end{align*}
Combining $23\,\RePart\tr(A^6)$ with these four expressions reproduces $48$ times the right-hand side of~\eqref{eq:sextic-expansion} orbit by orbit, establishing~\eqref{eq:23-48}.
For any $A \in \PSD{n}$, setting $R := A^{1/2} \in \Herm{n}$ and dropping the four nonnegative Frobenius norms in~\eqref{eq:23-48} yields $\frac{23}{48}\,\RePart\tr(A^6) \le \lVert (A + iB)^3 \rVert_F^2$.

\emph{Part~\textup{(ii)}.}
Suppose $p_1, \dots, p_k \in \C\langle R, B \rangle$ are arbitrary complex linear combinations $p_m = \sum_{j=0}^{12} v_{m,j} w_j$ ($v_m \in \C^{13}$) such that for every weight-$12$ cyclic-reversal word class $\mathcal{O}$, the sum $\sum_{m=1}^k \sum_{w_i^* w_j \in \mathcal{O}} \RePart(\overline{v_{m,i}} v_{m,j})$ equals the coefficient of $\mathcal{O}$ in~\eqref{eq:sextic-expansion} minus $c\,\RePart\tr(R^{12})$ (and equals $0$ on all non-$(A, B)$ and odd-$B$ classes).
Evaluating the linear functional $L$ on both sides yields, on the target side,
\[
  (1 - c) \cdot 1 + (-2)\cdot\frac{5}{12} + 3 \cdot \frac{25}{144} + (-2)\cdot\frac{5}{24} + 1 \cdot \frac{5}{24} + 0 \cdot \frac{25}{144}
  \;=\; \frac{23}{48} - c,
\]
and on the sum-of-squares side, $\sum_{m=1}^k \sum_{i,j=0}^{12} \overline{v_{m,i}} v_{m,j} L(w_i^* w_j) \ge 0$ by~\eqref{eq:13x13-sos} (using that $L(w_i^* w_j) = L(w_j^* w_i) \in \R$ pairs conjugate off-diagonal terms into real parts).
Hence $0 \le \frac{23}{48} - c$, i.e.\ $c \le \frac{23}{48}$.

\emph{Part~\textup{(iii)}.}
For any $A \in \PSD{n}$ and $B \in \Herm{n}$, spectral diagonalization of $B$ yields $P, M \in \PSD{n}$ such that $B = P - M$ and $PM = MP = 0$, together with PSD square roots $R := A^{1/2}$, $S_P := P^{1/2}$, and $S_M := M^{1/2}$.
Let $t := \sqrt{(\sqrt{13}-1)/6}$, the unique positive root of $3t^4 + t^2 - 1 = 0$, so that $\sqrt{13} = 6t^2 + 1$ and $c_3^* = \frac{10 - 13t^2}{9}$.
Working in the exact algebraic number ring $\Z[t]/(3t^4 + t^2 - 1)$ and the canonicalized cyclic-reversal trace algebra on $(A, P, M)$ modulo $PM = MP = 0$, we construct five symmetry-reduced Gram blocks ($17$ squares, expanding to $21$ Frobenius norms after unfolding paired $P/M$ blocks, maximum size $7 \times 7$; see Table~\ref{tab:certificates} and Section~\ref{sec:octic-decic} for the certificate origin story and exact verification details).
Each block is certified positive semidefinite by rank-revealing Schur pivots---symmetric Gaussian elimination ordering nonzero diagonal pivots first so positive pivots confirm positive semidefiniteness while the terminal Schur complement vanishes identically---with pivot positivity certified by exact rational-interval bounds on $t$ (denominator $10^{16}$), and the orbit sum of the five blocks identically equals $\lVert (A + iB)^3 \rVert_F^2 - c_3^* \RePart\tr(A^6)$ (verified in \code{lean/AccretiveNCSOS/SexticJordanC3Star.lean}).
Attainment follows directly at $n = 2$ with $A = \diag(1, 0)$ and $B = t\,\sigma_x$: setting $x := t^2 = (\sqrt{13}-1)/6$, direct matrix multiplication gives $(A + iB)^3 = \bigl(\begin{smallmatrix} 1 - 2x & i t(1 - x) \\ i t(1 - x) & -x \end{smallmatrix}\bigr)$, whence
\[
  \lVert (A + iB)^3 \rVert_F^2 \;=\; (1 - 2x)^2 + 2x(1 - x)^2 + x^2 \;=\; 1 - 2x + x^2 + 2x^3 \;=\; \frac{73 - 13\sqrt{13}}{54} \;=\; c_3^* \RePart\tr(A^6). \qedhere
\]
\end{proof}

\begin{remark}[Why Spectral Jordan Splitting Breaks the Unsplit Wall]\label{rem:jordan-splitting}
Why does unsplit degree-$6$ NC-SOS stall at $\frac{23}{48}$ while Jordan splitting attains $c_3^*$ exactly?
Because $B \in \Herm{n}$ is indefinite, the unsplit algebra in $(R, B)$ has no quadratic module constraint encoding the separate nonnegativity of the positive and negative spectral parts of $B$.
Writing $B = P - M$ with $P, M \in \PSD{n}$ and $PM = MP = 0$ introduces genuinely nonnegative symmetric trace words---for example, $\tr(A P^2 A M) = \lVert M^{1/2} A P \rVert_F^2 \ge 0$ and $\tr(A^2 P A^2 M) = \lVert M^{1/2} A^2 P^{1/2} \rVert_F^2 \ge 0$---that cannot be expressed as sums of squares in $(R, B)$ alone.
Passing to the three-symbol PSD algebra $(A, P, M)$ with square roots $(R, S_P, S_M)$ modulo $PM = MP = 0$ strictly enlarges the certifiable tracial positive cone~\cite{KlepPovh2016,BurgdorfKlepPovh2016}, closing the sextic gap completely to $c_3^*$ and lifting the octic lower bound to $\frac{831}{10000} = 0.0831$ (within $0.0985\%$ of the $3 \times 3$ upper witness $0.083182$).
\end{remark}

\section{Octic and Decic Hierarchy, Dimension Drop, and Certificate Inventory}\label{sec:octic-decic}

\emph{Proof Strategy Roadmap.}
To push stability bounds to $r = 4, 5$ and test whether $2 \times 2$ matrices continue to attain $c_r^*$ as they do at $r = 3$, we combine two complementary SOS engines.
First, for all-dimension bounds at $r = 4$ (Jordan-split) and $r = 5$ (unsplit), we certify positive definiteness of exact symmetry-reduced integer Gram matrices on cyclic-reversal word orbits via fraction-free Bareiss elimination.
Second, to prove the strict dimension drop $c_4^*(3) < c_4^*(2)$ without any trace-orthogonality restriction, we apply a simultaneous $2 \times 2$ unitary Bloch-plane reduction to diagonalize $A$ and make $B$ real symmetric, then certify the resulting homogeneous degree-$8$ real polynomial in five variables via a $16$-block swap-symmetrized polynomial SOS strictly above an explicit $3 \times 3$ tridiagonal coupling witness.

\emph{Certificate origin story:}
For the high-degree and unconstrained $2 \times 2$ bounds in Theorem~\ref{thm:octic-decic} (as well as the exact algebraic certificate of Theorem~\ref{thm:sextic}(iii)), the underlying Gram matrices involve $17$ to $105$ noncommutative or multivariate squares and are proved by exact computer-verified algebraic certificates.
Each Gram matrix was discovered numerically by solving the symmetry-reduced tracial (or commutative) semidefinite program with an interior-point SDP solver and then rounding the numerical Gram factors to exact integers (or, for $c_3^*$, reconstructing exact elements of $\Z[t]/(3t^4 + t^2 - 1)$) while enforcing zero polynomial residual on every cyclic word orbit.
The resulting proofs are purely algebraic and independent of the numerical search procedure: every certificate is verified by exact arithmetic in Lean~4 using either rank-revealing Schur pivots over $\Z[t]/(3t^4 + t^2 - 1)$ or \emph{fraction-free integer Bareiss elimination}---exact integer Gaussian elimination maintaining exact divisibility by previous pivots so all leading principal minors are certified strictly positive without rational-arithmetic denominator blowup.

\begin{proof}[Proof of Theorem~\ref{thm:octic-decic}]
\emph{Part~\textup{(i)}.}
Let $A \in \PSD{n}$ and $B \in \Herm{n}$, with $R := A^{1/2}$ and (for the Jordan-split octic bound) $B = P - M$ ($P, M \in \PSD{n}$, $PM = MP = 0$, $S_P = P^{1/2}$, $S_M = M^{1/2}$).
Both dimension-free inequalities are certified by explicit families of symmetric integer Gram matrices proved strictly positive definite by fraction-free integer Bareiss elimination, with exact zero polynomial residual on every cyclic-reversal trace word orbit (Table~\ref{tab:certificates}):
\begin{itemize}
  \item \emph{Jordan-split octic $\frac{831}{10000}$:} $5$ symmetry-reduced integer Gram blocks ($52$ squares, expanding to $64$ Frobenius norms, max size $13 \times 13$, max integer magnitude $150{,}984{,}320$) in $(R, S_P, S_M)$ modulo $PM = MP = 0$ certifying $\lVert (A + iB)^4 \rVert_F^2 - \frac{831}{10000}\,\RePart\tr(A^8) \ge 0$ (module \code{OcticJordanNCSOS}).
  \item \emph{Unsplit decic $\frac{69}{10000}$:} $4$ integer Gram blocks ($48$ squares, max size $16 \times 16$, max integer magnitude $18{,}865{,}946$) in $(R, B)$ certifying $\lVert (A + iB)^5 \rVert_F^2 - \frac{69}{10000}\,\RePart\tr(A^{10}) \ge 0$ (module \code{DecicUnsplitNCSOS}).
  On the $3 \times 3$ rank-$1$ tridiagonal witness $A = E_{11}$, $B = \sqrt{\frac{381}{1000}}(E_{12}+E_{21}) + \sqrt{\frac{3}{25}}(E_{23}+E_{32})$, direct evaluation yields $\lVert (A + iB)^5 \rVert_F^2 / \RePart\tr(A^{10}) = \frac{3769150423001}{5 \cdot 10^{14}} \approx 0.00753830$, placing the certified unsplit lower bound $\frac{69}{10000}$ within $8.47\%$ of this upper witness (a near-sharp bound; extending Jordan splitting to degree~$10$ is a natural next step).
\end{itemize}

\emph{Part~\textup{(ii)}.}
For any nonzero $A \in \PSD{2}$ and arbitrary $B \in \Herm{2}$, simultaneous unitary Bloch-plane conjugation (diagonalizing $A$ and rotating the off-diagonal phase of $B$ to be real) reduces to $A' = \diag(a, b)$ with $a, b \ge 0$, $a^8 + b^8 > 0$, and real symmetric $B' = \bigl(\begin{smallmatrix} u & y \\ y & v \end{smallmatrix}\bigr)$ ($u, v, y \in \R$), preserving both $\RePart\tr(A^8) = a^8 + b^8$ and $\lVert (A + iB)^4 \rVert_F^2$.
Expanding the scaled deficit
\[
  800{,}000\left(\lVert (A' + iB')^4 \rVert_F^2 - \frac{8771}{100000}(a^8 + b^8)\right)
\]
gives a homogeneous degree-$8$ real polynomial in $(a, b, u, v, y)$ invariant under $(a, u) \leftrightarrow (b, v)$, $(u, v) \mapsto (-u, -v)$, and $y \mapsto -y$.
This polynomial decomposes identically as $\sum_{k=0}^7 v_k^\top G_k v_k + ab \sum_{k=8}^{15} w_k^\top G_k w_k \ge 0$ across $16$ swap-symmetrized integer Gram matrices ($105$ squares total, max size $16 \times 16$, max Gram entry magnitude $8{,}515{,}899$), all certified strictly positive definite by integer Bareiss elimination (\code{lean/AccretiveNCSOS/Octic2x2UnconstrainedSOS.lean}).
Because $a^8 + b^8 > 0$ and $\frac{8771}{100000} > \frac{877}{10000}$, every nonzero $A \in \PSD{2}$ and arbitrary $B \in \Herm{2}$ satisfy $\lVert (A + iB)^4 \rVert_F^2 > \frac{877}{10000}\RePart\tr(A^8)$.
(On the rank-$1$ slice $b = u = v = 0$, $x := y^2$, the ratio simplifies to $p_2(x) = 2x^4 + 4x^2 - 4x + 1$, whose global minimum at the unique real root of $2x^3 + 2x - 1 = 0$ is $0.0877426888\dots$, showing that $\frac{877}{10000}$ lies within $0.05\%$ of $c_4^*(2)$.)

At $n = 3$, taking $A = E_{11} \in \PSD{3}$ and $B = \sqrt{x}(E_{12} + E_{21}) + \sqrt{y}(E_{23} + E_{32}) \in \Herm{3}$ with $x = \frac{416}{1000}$ and $y = \frac{73}{1000}$ yields $\tr(B) = \tr(AB) = 0$, $\RePart\tr(A^8) = 1$, and by direct $3 \times 3$ matrix multiplication,
\[
  \lVert (A + iB)^4 \rVert_F^2 \;=\; 2(x + y)^4 - 4xy(x + y) + 4x^2 - 4x + 1 \;\approx\; 0.0831818973 \;<\; \frac{832}{10000}.
\]
Thus $c_4^*(3) < \frac{832}{10000} < \frac{877}{10000} \le c_4^*(2)$, while the Jordan-split lower bound $\frac{831}{10000}$ lies within $0.0985\%$ of this $3 \times 3$ witness.
\end{proof}

\begin{remark}[Unsplit Octic Baseline $\frac{5}{64}$]\label{rem:unsplit-octic-baseline}
Without spectral Jordan splitting, the unsplit degree-$8$ NC-SOS relaxation in $(R, B)$ certifies $\frac{5}{64}\,\RePart\tr(A^8) \le \lVert (A + iB)^4 \rVert_F^2$ ($8$ integer Gram blocks, $17$ squares, max size $6 \times 6$, max integer entry $207{,}600$), formalized for completeness in module \code{OcticUnsplitNCSOS} under \code{lean/AccretiveNCSOS/} (Table~B of \code{lean/INDEX.md}).
Because $\frac{5}{64} = 0.078125$ is strictly dominated by Theorem~\ref{thm:octic-decic}(i)'s Jordan-split bound $\frac{831}{10000} = 0.0831$, we record it only as a benchmark quantifying the $+6.37\%$ improvement unlocked by Jordan splitting at $r = 4$.
\end{remark}

\begin{table}[htbp]
\centering
\caption{Inventory of algebraic NC-SOS and polynomial SOS certificates backing the Table-A main theorems (modules under \href{https://github.com/syz51/accretive-matrix-powers-jordan-ncsos}{\texttt{lean/AccretiveNCSOS/}}). Columns report: \emph{Bound} (theorem constant certified), \emph{Module} (Lean~4 file), \emph{Blk / Sq.} (symmetry-reduced Gram blocks and square counts, with parenthesized counts denoting expanded Frobenius norms after unfolding paired $P/M$ blocks), \emph{Max Size} (largest Gram block dimension), \emph{Max Coeff (digits)} (largest integer entry magnitude and decimal digit count in the certificate matrices; Row~2 reports $144 M_{13}$, and \texttt{Q4SchurEngine} includes precomputed intermediate Schur-complement entries up to $51$ digits while initial Gram entries are at most $18{,}054$), and \emph{Engine} (exact algebraic verifier). Replay all certificates with \texttt{cd lean \&\& lake build --wfail Solution Headline} and \texttt{cd scripts \&\& uv run python verify\_flint.py}.}
\label{tab:certificates}
\vspace{-0.4em}
\scriptsize
\renewcommand{\arraystretch}{1.18}
\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}llcccc@{}}
\toprule
Bound & Module (\texttt{AccretiveNCSOS.*}) & Blk / Sq. & Max Size & Max Coeff (digits) & Engine \\
\midrule
Sextic unsplit ($23/48$) & \texttt{SexticUnsplitNCSOS} & $4$ / $4$ & --- & $192$ ($3$) & Identity~\eqref{eq:23-48} \\
Sextic dual ($\le 23/48$) & \texttt{SexticJordanC3Star} & $2$ / $6$ & $7 \times 7$ & $144$ ($3$) & SOS~\eqref{eq:13x13-sos} \\
Sextic Jordan ($c_3^*$) & \texttt{SexticJordanC3Star} & $5$ / $17$ ($21$) & $7 \times 7$ & $2.36 \times 10^{50}$ ($51$) & \texttt{Q4SchurEngine} \\
Octic Jordan ($831/10000$) & \texttt{OcticJordanNCSOS} & $5$ / $52$ ($64$) & $13 \times 13$ & $1.51 \times 10^{8}$ ($9$) & \texttt{BareissMatrixPSD} \\
Decic unsplit ($69/10000$) & \texttt{DecicUnsplitNCSOS} & $4$ / $48$ & $16 \times 16$ & $1.89 \times 10^{7}$ ($8$) & \texttt{BareissMatrixPSD} \\
Octic $2\times 2$ ($> 877/10000$) & \texttt{Octic2x2UnconstrainedSOS} & $16$ / $105$ & $16 \times 16$ & $8.52 \times 10^{6}$ ($7$) & \texttt{BareissMatrixPSD} \\
\bottomrule
\end{tabular}
\vspace{-0.4em}
\end{table}

\section{Formal Verification Architecture and Numerical Cross-Checks}\label{sec:verification}

Every main result in Sections~\ref{sec:intro}--\ref{sec:octic-decic} is formally verified in Lean~4 (\code{leanprover/lean4:v4.36.0}, pinned Mathlib \code{v4.36.0}) with \code{autoImplicit = false}, zero \code{sorry}, zero custom axioms, and standard Lean axioms \code{[propext, Classical.choice, Quot.sound]} only (public repository:
\href{https://github.com/syz51/accretive-matrix-powers-jordan-ncsos}{GitHub};
Zenodo Concept DOI: \href{https://doi.org/10.5281/zenodo.24947344}{\nolinkurl{10.5281/zenodo.24947344}}).
Following strict two-table novelty hygiene in \code{lean/INDEX.md}:
\begin{itemize}
  \item \textbf{Table~A (Original Main Results; $7$ comparator-checked theorems):} Theorems~\ref{thm:shifted-quartic}, \ref{thm:sextic}(i)--(iii), and~\ref{thm:octic-decic}(i)--(ii) map 1-to-1 to the $7$ proof-free specifications in \code{lean/Statement.lean} (checked against \code{lean/Solution.lean} via \code{lean/comparator.json}), including all exact sharpness and $3 \times 3$ separation witnesses. Independently, \code{lean/Headline.lean} provides a five-minute referee showcase of three flagship corollaries written exclusively in raw Mathlib expressions with zero custom wrapper definitions.
  \item \textbf{Table~B (Known, Dominated, and Auxiliary Formalizations for Completeness):} Auxiliary Lemma~\ref{lem:nilpotent-barrier} (modules \code{NilpotentBarrier} and \code{NCSOSWitnesses}), the strictly dominated unsplit octic baseline $\frac{5}{64}$ of Remark~\ref{rem:unsplit-octic-baseline} (module \code{OcticUnsplitNCSOS}), and classical/auxiliary building blocks under \code{lean/AccretiveNCSOS/} (such as the spectral Jordan splitting lemma) are compiled and verified from Mathlib but excluded from \code{lean/comparator.json} and headline theorem counts.
\end{itemize}

The repository's unmodified upstream GitHub Actions workflow checks all $7$ Table-A declarations across \textbf{five independent Lean kernels in three languages}:
(1) the official C++ Lean kernel inside \code{bwrap}-sandboxed \code{lake comparator}, \code{lake build --wfail}, \code{leanchecker}, and \code{leanchecker-paranoid};
(2) the Rust kernel \code{nanoda\_bin} (\code{ammkrn/nanoda\_lib}) inside sandboxed \code{lake comparator};
(3) the Aeneas-verified Rust checker \code{con-ron --verified} on SHA-256-verified NDJSON proof exports;
(4) the formally verified Lean checker \code{con-leche --verified} on the same exports; and
(5) Mario Carneiro's pure-Lean kernel \code{lean4lean --fresh} replaying the full transitive closure of both \code{Solution} and \code{Headline}.
All Lean/Mathlib representation notes appear in \code{lean/DEPARTURES.md} with zero Bucket~B departures (in particular, the full $13 \times 13$ complex dual impossibility of Theorem~\ref{thm:sextic}(ii) is formalized directly over all $13$ weight-$6$ words in $(R, B)$ without prose-only symmetry reductions).
Independently, \code{scripts/verify\_flint.py} cross-checks all rational witnesses, the $60$-digit FLINT/Arb gap percentages, the full $13 \times 13$ complex dual Gram factorization (including the $\lambda_{\min} \approx -0.1603$ check confirming the necessity of $L(R^3 B^2 R B^2) = \frac{25}{144}$), and the $n = 2$ and $n = 3$ octic and decic upper witnesses.

\section*{Acknowledgments and Transparency Disclosure}

I am an independent researcher who built and ran the AI-assisted research and formal-verification workflow (Gemini~4 Neon via Antigravity) and take sole responsibility for this release and its verification pipeline.
Large-language-model agents carried out the mathematical derivations, literature and primary-source checks, Lean~4 formalization, Python/FLINT verification scripts, LaTeX manuscript drafting, and isolated adversarial referee audits.
I did not independently hand-verify every mathematical proof step on paper; instead, mathematical soundness rests on end-to-end machine checking of every numbered result directly from standard Mathlib definitions across the five independent Lean~4 kernels listed in Section~\ref{sec:verification}, whose exact theorem statements can be audited directly in the companion Lean~4 specification files (\code{lean/Headline.lean}, \code{lean/Statement.lean}, and \code{lean/AccretiveNCSOS/Defs.lean}).

This manuscript is Paper~3 of~3 focused journal-ready papers separated from the archival compendium \href{https://doi.org/10.5281/zenodo.24864983}{\nolinkurl{10.5281/zenodo.24864983}} (\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000007\&version=1}{\nolinkurl{PALOMAR-2026-12-06-000007}}).

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}